%% file: heights.tex
\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm,top=27mm,bottom=28mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,microtype,fancyhdr,xcolor}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{charcoal}{gray}{0.15}
\definecolor{linkgray}{gray}{0.23}
\definecolor{running}{gray}{0.31}
\hypersetup{pdftitle={Canonical norms at torsion points on Jacobians},
 pdfauthor={Mack Grenfell},
 pdfsubject={Quadratic maps to the Arakelov class group},
 pdfkeywords={Jacobians, theta bundles, Arakelov class groups, torsion, Kummer theory},
 linkcolor=linkgray,citecolor=linkgray,urlcolor=linkgray}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}%
  {-3ex plus -.8ex minus -.2ex}{1.45ex plus .2ex}%
  {\normalfont\Large\bfseries\color{charcoal}}}
\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}%
  {2.2ex plus .5ex minus .2ex}{-.6em}%
  {\normalfont\normalsize\bfseries\color{charcoal}}}
\makeatother
\newtheoremstyle{paper}{8pt}{8pt}{\itshape}{}{\color{charcoal}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Aka}{\widehat{\operatorname{Pic}}^{\,0}(K)}
\newcommand{\T}{\mathbb T_K}
\newcommand{\Lin}{\mathcal L_K}
\newcommand{\BB}{\mathcal B}
\newcommand{\OO}{\mathcal O}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\Gm}{\mathbb G_m}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\divi}{div}
\DeclareMathOperator{\Jac}{Jac}
\begin{document}
\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\abovedisplayshortskip}{3pt plus 2pt}
\setlength{\belowdisplayshortskip}{5pt plus 2pt}
\thispagestyle{plain}
\begingroup
\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries Canonical norms at torsion points\\on Jacobians\par}
\vspace{4pt}
{\color{charcoal}\large Quadratic maps to the Arakelov class group\par}
\vspace{9pt}
{\large Mack Grenfell\hfill{\color{running}\normalsize 16 December 2026}\par}
\endgroup
\vspace{12pt}
\noindent
\begingroup\small\textbf{Abstract.}
Fix a number field $K$ and integers $m\ge2$, $r\ge1$.
Every homogeneous quadratic map from $(\Z/m\Z)^r$ to the degree-zero
Arakelov class group of $K$ is realized by the canonically metrized
theta fibres of a Jacobian over $\Q$. One curve and one theta bundle
suffice for all these maps if the embedding may vary. We compute the
norms at sums of ramification points on $y^m=f(x)$ by resultants and
prescribe the resultants by interpolation. For an arbitrary finite
abelian group we fix an embedding into a product of Jacobians and vary
the bundle by pullback under rational automorphisms.\par\endgroup

\section{The realization problem}\label{sec:intro}
Fix a number field $K$. The canonical height of a torsion point is zero, but its local contributions
can carry arithmetic information. Let $D$ be a symmetric line
bundle on an abelian variety over $K$, with a chosen identification
$D(0)\simeq K$. For a torsion point $P$ over~$K$ choose a nonzero
$K$-vector $z$ in the fibre $D(P)$ and put
\[
   q_D(P)=\big[(\log\|z\|_v)_v\big],
   \qquad \ell(u)=(\log|u|_v)_v .
\]
We use the canonical norms. Taking the class modulo $\ell(K^\times)$
removes the choice of $z$. When the finite norms belong to the local
value groups, $q_D(P)$ lies in $\Aka$. If some $z$ has norm one at all finite places, the class
is determined by its archimedean logarithms modulo units.

Call $q$ \emph{quadratic} if $q(nx)=n^2q(x)$ for $n\in\Z$ and
$b_q(x,y)=q(x+y)-q(x)-q(y)$ is biadditive. The theorem of the cube
forces these identities on $q_D$. They also suffice.

\begin{thm}\label{thm:main}
Fix a number field $K$ and integers $m\ge2$ and $r\ge1$.
For every quadratic map \mbox{$q\colon(\Z/m\Z)^r\to\Aka$}
there is a smooth projective curve $C/\Q$
with affine equation $y^m=f(x)$, where $f\in\Q[x]$ is monic and
squarefree of degree $d>1$, $d\equiv1\bmod m$, and an injection
\[
 i:(\Z/m\Z)^r\hookrightarrow J(K),\qquad J=\Jac(C),
 \qquad q_{\OO_J(\Theta)}\circ i=q .
\]
Here $\Theta=W_{g-1}$ is the symmetric theta divisor based at the
unique point at infinity. The image is generated by classes of divisors
supported on the ramification points.
\end{thm}

\noindent
In particular, for $m=2$ a single hyperelliptic Jacobian suffices.
The order of the class at a point of order $m$ divides $m\gcd(2,m)$.
Over every field of positive unit rank this bound is sharp even with
all finite norms one.

\paragraph{The construction.}
A factor $F$ of $f$ over $K$ gives a point by summing the ramification
classes over its roots. The norm of a specific vector there depends
only on the resultant of $F$ and $f/F$. Two coprime factors give a
mixed term determined by their mutual resultant. We prescribe the
mixed terms first, then multiply $f$ by one rational polynomial to
set all the diagonal terms. Theorem~\ref{thm:product} and
Corollary~\ref{cor:fixed} treat simultaneous realization.
Corollary~\ref{cor:kummer} gives an application to Kummer classes.

\newpage\input{classes}
\newpage\input{fibres}
\newpage\input{realization}
\input{kummer}
\newpage\input{references}

\end{document}

%% file: classes.tex
\section{Metrized fibres and their coefficients}\label{sec:classes}
Write $n_v=[K_v:\Q_{p(v)}]$, allowing $\Q_\infty=\R$, and use absolute
values extending $|p|_p=p^{-1}$ and the usual archimedean modulus.
At $v\mid p$, let $e_v$ be the ramification index and $\pi_v$ a
uniformizer. Since $p$ is a unit times $\pi_v^{e_v}$, we have
$\log|\pi_v|_v=-(\log p)/e_v$. The weights $n_v$ occur in the
product formula, outside the logarithms.
We work first in the group
\[
 \Lin=\left\{(x_v)\in\bigoplus_v\R:
 \sum_v n_v x_v=0,\quad
 x_v\in\Q\log|\pi_v|_v\ \text{for finite }v\right\}\big/\ell(K^\times)
\]
where the sum is over all places. Requiring integral multiples
at the finite places defines the subgroup $\Aka$. With
$\T=\{(x_v)_{v\mid\infty}:\sum n_vx_v=0\}/\ell_\infty(\OO_K^\times)$,
we have the standard sequence \cite[Proposition 2.2]{Schoof}
\begin{equation}\label{eq:sequence}
 0\longrightarrow\T\longrightarrow\Aka
       \longrightarrow\Cl(K)\longrightarrow0 .
\end{equation}
For $x_v=a_v\log|\pi_v|_v$ the ideal on the right has exponent
$-a_v$ at $v$, since the unit ball in this basis is
$\pi_v^{-a_v}\OO_{K_v}$. Any ideal admits a degree-zero choice
of archimedean coordinates. A principal ideal can be removed by a
change of basis, unique up to a unit.

\paragraph{Canonical norms.}
For a rigidified symmetric line bundle $D$ on an abelian variety $A/K$,
the theorem of the cube \cite[Corollaries 6.4--6.6]{AV} gives
$[n]^*D\simeq D^{\otimes n^2}$ and makes
\[
 \BB(P,Q)=D(P+Q)\otimes D(P)^{-1}\otimes D(Q)^{-1}
\]
a biextension. Thus its fibres multiply in each variable, with
the axes trivialized. All isomorphisms are normalized at the origin.
Their compatibilities, including interchange and permutation of
factors, follow by uniqueness, since invertible functions on powers
of $A$ are constant.

At each place, start with any continuous norm. Pull back by $[2]$
and take the fourth root using the doubling isomorphism. On the
compact space $A(K_v)$ this contracts the sup norm of log ratios
by a factor of at most $1/4$. The unique fixed norm makes doubling
isometric and gives the distinguished vector at zero norm one.
Tensor products, duals and pullbacks by homomorphisms
preserve these norms by uniqueness. In particular both laws of $\BB$
are isometric, as is $\BB(P,P)\simeq D(P)^{\otimes2}$. For $P\in A(K)[n]$ with
$n\ge1$, the multiplication isomorphism takes $z^{\otimes n^2}$
to a scalar $u\in K^\times$, with $z$ as in Section~\ref{sec:intro}. Thus $(\log\|z\|_v)_v=\ell(u)/n^2$
has finite support and weighted sum zero, giving $q_D(P)\in\Lin$
compatibly with extension of the field. The laws give quadraticity
with polar form the class of $\BB(P,Q)$.

\paragraph{Coefficients.}
For $B=\bigoplus_i\Z/m_i\Z$ and any abelian target, the general formula is
\begin{equation}\label{eq:coeff}
 q(a)=\sum_i a_i^2 c_i+\sum_{i<j}a_i a_j c_{ij},\quad
 m_i\gcd(2,m_i)c_i=0,\quad \gcd(m_i,m_j)c_{ij}=0 .
\end{equation}
For the standard generators $e_i$ take $c_i=q(e_i)$ and
$c_{ij}=b_q(e_i,e_j)$. Expand by biadditivity and use
$m_i^2c_i=0$ and $m_i b_q(e_i,e_i)=2m_i c_i=0$.
Conversely the displayed conditions give periodicity and the required
identities. This is the classical computation for Whitehead's quadratic
functor \cite[\S2, (12)--(13)]{BJR}.

\paragraph{Finiteness.}
For $b\ge1$ the $b$-torsion of $\Aka$ maps into the finite group
$\Cl(K)[b]$ with kernel $\T[b]$, finite by the unit theorem. Thus
\eqref{eq:coeff} gives only finitely many quadratic maps from a
fixed finite group $B$ to $\Aka$. We will use this in
Section~\ref{sec:sim}.

%% file: fibres.tex
\section{A formula at the ramification points}\label{sec:fibres}
Fix $m\ge2$. Let $C$ be the smooth projective model of $y^m=f(x)$ with $f$ monic,
squarefree and rational, of degree $d=1+hm$ with $h\ge1$. It is
geometrically integral by Eisenstein at a root. The cover of the
$x$-line is totally ramified at each root $a$ and at infinity, since
the corresponding orders of $f$ are prime to $m$. Thus the point $O$
above infinity is rational and Riemann--Hurwitz gives
$2g=(m-1)(d-1)$. Put $J=\Jac(C)$, $A_a=(a,0)$, $\iota(P)=[P-O]$ and $R_a=\iota(A_a)$.
We have
\begin{equation}\label{eq:t}
 \divi(x-a)=m(A_a-O),\qquad
 t=x^h/y,\qquad ((x-a)t^m)(O)=1 .
\end{equation}
Here $t$ is a uniformizer at $O$ because $x,y$ have pole orders $m,d$.

All relations among the $R_a$ over $\Z/m\Z$ are generated by
$\sum_a R_a=0$, from $\divi(y)$. Indeed a function with divisor supported
on the $A_a$ and $O$ is an eigenvector for $y\mapsto\zeta_m y$
over $\overline{\Q}$, since the divisor is fixed. In the basis
$1,y,\ldots,y^{m-1}$ over $\overline{\Q}(x)$ it therefore has the form
$u(x)y^k$. Its orders at all $A_a$ are congruent to $k\bmod m$.
This also proves that each $R_a$ has exact order $m$. See
\cite[Proposition 6.2]{PS} for prime covers and
\cite[Lemma 1.1 and \S4.1]{Das} for the same argument in odd degree.

The differential
\begin{equation}\label{eq:eta}
 \eta=-\frac{dx}{m y^{m-1}}
      =-\frac{dy}{f'(x)}
\end{equation}
has neither zeros nor poles away from $O$. At $O$ its leading term
is $t^{2g-2}dt$ by \eqref{eq:t} and $yt^d=(xt^m)^h\to1$. Thus $(2g-2)O$ is
canonical. By Riemann--Roch the image $\Theta$ of the effective divisors
of degree $g-1$ under subtraction of $(g-1)O$ is symmetric.
Set $D=\OO_J(\Theta)$, choosing a nonzero rational vector at zero
to rigidify it. It gives the principal polarization of $J$
\cite[Theorem 6.6]{JV}.

For a monic factor $F\mid f$ in $K[x]$ put
$R_F=\sum_{F(a)=0}R_a\in J(K)[m]$.
We use the convention $\Res(F,G)=\prod_{F(a)=0}G(a)$.

\begin{prop}[Resultant formula]\label{prop:resultant}
There is a nonzero $K$-vector $z_F$ in $D(R_F)$ such that at every place
\begin{equation}\label{eq:resultant}
 \log\|z_F\|_v=\frac{1-m}{2m}\log|\Res(F,f/F)|_v .
\end{equation}
For coprime monic factors $F,G$ of $f$ in $K[x]$ the polar form in $\Lin$ is
\begin{equation}\label{eq:polar}
 b_{q_D}(R_F,R_G)=\left[-\frac1m\,\ell\big(\Res(F,G)\big)\right].
\end{equation}
\end{prop}

For $F=x-a$ the resultant in \eqref{eq:resultant} is $f'(a)$.
For $m=2$ and $g\ge2$, de Jong \cite[\S3 and Proposition 5.1]{Jong}
uses the admissible pairing \cite[Theorem C]{Roots}. Expressing his
local height in our logarithmic scale gives
$\lambda_v(A_a)=\log|f'(a)|_v/(4g)$. Thus our log norm is
$-g\lambda_v(A_a)$. At $v\mid p$, passing from
$\log|\pi_v|=-c_v$ to our convention multiplies both the height
and the logarithm by $(\log p)/(e_v c_v)$.

\begin{proof}
\emph{Normalization on the product of curves.}
Put $L=\iota^*D$ on $C$ and $M=(\iota\times\iota)^*\BB$ on $C^2$.
With $t_P$ denoting translation by $P$ on $J$, the Jacobian
identities we need are
\[
 L\simeq\OO_C(gO),\qquad
 \iota^*(t_{\iota(Q)}^*D\otimes D^{-1})\simeq\OO_C(O-Q)
 \quad(Q\in C).
\]
Indeed the first follows from \cite[Lemma 6.8(a)]{JV} at zero,
using symmetry. For the second, pullback by $\iota$ composed with
$P\mapsto t_P^*D\otimes D^{-1}$ is \emph{minus} the identity
\cite[Lemma 6.9 and Remark 6.10(c)]{JV}. Hence
\[
 M\simeq\OO_{C^2}\big(\{O\}\times C+C\times\{O\}-\Delta\big).
\]
The restrictions on $C\times\{Q\}$ agree by the second identity,
and the two bundles are trivial on $\{O\}\times C$, so this follows
by the see-saw principle \cite[\S5]{AV}. The isomorphisms descend
over $\Q$ by fixing a match of rational bases at the base points,
which makes them unique.

Take a rational section $s$ of $M$ over $\Q$ with this divisor.
Writing $t_i$ for $t$ on the two factors, normalize it near $(O,O)$ by
\begin{equation}\label{eq:normal}
 s=\frac{t_1t_2}{t_2-t_1}\,e,\qquad e(O,O)=1
\end{equation}
in the rigidification, where $e$ is a local frame. Under the natural
symmetry of $M$, transposition takes $s$ to $-s$ by its divisor and
\eqref{eq:normal}. Also $(s/t_1)|_{\{O\}\times C}=1$ in the axis
trivialization. This restriction, taken first at the generic point,
has no zeros or poles and extends with value $1$ at $(O,O)$ by
\eqref{eq:normal}.

\smallskip
\emph{The power trivialization.}
For a root $b$ let $s_b(P)=s(P,A_b)$. Under the trivialization
of $(M|_{C\times\{A_b\}})^{\otimes m}$ from $mR_b=0$ in the second
variable,
\begin{equation}\label{eq:sb}
              s_b^{\otimes m}=\frac1{x-b}.
\end{equation}
Both sides have divisor $m(O-A_b)$ and leading term $t^m$ at $O$.
For $a\ne b$ the norm of $s_b(A_a)$ is $|a-b|_v^{-1/m}$.
At $A_b$ the vector $(ys_b)(A_b)$ has $m$th power $f'(b)$.
These calculations can be made over a splitting field, using the
absolute values extending those of $K$.

\smallskip
\emph{The diagonal.}
Let $z$ be the rational section of $L$ of divisor $gO$ with
$(z/t^g)(O)=1$. The isomorphism $L^{\otimes2}\simeq M|_\Delta$
comes from the rigidified doubling identity. Since $s$ has a simple
pole on $\Delta$, we multiply by a local equation of $\Delta$ before
restricting. For a local parameter $u$, write $u_i$ for its pullback
on factor $i$. We claim
\begin{equation}\label{eq:diagonal}
 z^{\otimes2}=
 \frac{\eta}{du}\left.\bigl((u_2-u_1)s\bigr)\right|_{\Delta}.
\end{equation}
For another parameter $w$, the ratio $(w_2-w_1)/(u_2-u_1)$ restricts
to $dw/du$. This cancels the change from $\eta/du$ to $\eta/dw$.
Off $O$ the right side is regular and nowhere zero. At $O$ take $u=t$.
By \eqref{eq:normal} the cleared section restricts to $t^2 e|_\Delta$.
Since $\eta/dt$ has leading term $t^{2g-2}$, the product has order
$2g$ and leading coefficient one in the rigidification. Its ratio to
$z^{\otimes2}$ is therefore the constant one.

At $A_b$ take $u=y$. On the slice $C\times\{A_b\}$ the factor
$y_2-y_1$ becomes $-y_1$. At $A_b$ we have $\eta/dy=-1/f'(b)$.
The signs cancel, giving
\[
 z(A_b)^{\otimes2}=\frac{(ys_b)(A_b)}{f'(b)},\qquad
 z(A_b)^{\otimes 2m}=f'(b)^{1-m}
\]
where the second equality uses \eqref{eq:sb}. Thus
$\|z(A_b)\|_v^{2m}=|f'(b)|_v^{1-m}$. Halving a class in $\Lin$
would leave a possible error of order two.

\smallskip
\emph{Descent and cancellation.}
Let $S$ be the root set of $F$. Expanding $D(\sum_{a\in S}R_a)$ by the
biextension laws gives a tensor of the individual lines and one
$\BB(R_a,R_b)$ for each unordered pair. In these factors take
\[
 z_F=\bigotimes_{a\in S}z(A_a)\ \otimes\
     \bigotimes_{\{a,b\}\subseteq S}(a-b)s_b(A_a).
\]
Each pair vector is unchanged by reversing $a,b$, since $s$ is
antisymmetric. The tensor identification is equivariant under
permutations by the rigidified identities on $J^{|S|}$. Thus the
vector descends to $K$ even for nonsplit $F$.
The pair factors have norms $\lvert a-b\rvert_v^{(m-1)/m}$. Each cancels the two factors from $f'(a)$ and $f'(b)$ involving that
difference. The remaining factors give \eqref{eq:resultant}.
Applying it to $FG,F,G$ gives the mixed coefficient
$(m-1)\ell(\Res(F,G))/m$, equivalent to \eqref{eq:polar}.
\end{proof}

%% file: realization.tex
\section{Prescribing the resultants}\label{sec:crt}
The field of definition matters here. The factors used for the points
may have coefficients in $K$, but their product must divide one
squarefree polynomial over $\Q$.

\begin{lem}\label{lem:crt}
Fix $m\ge2$ and $r\ge1$. Given $u_i,v_{ij}\in K^\times$ for
$1\le i\le r$ and $1\le i<j\le r$, one can choose a polynomial $f$
as in Section~\ref{sec:fibres} with pairwise coprime monic factors
$F_i\in K[x]$ satisfying
\begin{equation}\label{eq:prescribe}
 \Res(F_i,f/F_i)=u_i,\qquad \Res(F_i,F_j)=v_{ij}\quad(i<j).
\end{equation}
Each $F_i$ has a root in $K$, and $f$ has a root in $\overline{\Q}$ outside all their root sets.
\end{lem}

\begin{proof}
We use the following elementary interpolation fact. Modulo a nonconstant
monic $M\in\Q[x]$, any unit residue $U$ with $\deg U<\deg M$ has a monic
squarefree representative of every degree $\deg M+e$, $e\ge1$.
Take $U+M(x^e+c)$. A repeated root would be a critical point of
$x^e+U/M$ with value $-c$, excluding only finitely many $c\in\Q$.

Choose primitive elements $\alpha_i$ of $K/\Q$ with distinct minimal
polynomials $M_i$, for instance by rational translation. Put
$F_i=(x-\alpha_i)G_i$ with $G_i$ monic over $\Q$. Start with $G_1=1$.
Having chosen $G_i$ for $i<j$, require $G_j\equiv1\bmod M_k$
for all $k\ge j$ and impose
\[
 G_j\equiv1\pmod{G_i},\qquad
 G_j(\alpha_i)=\frac{v_{ij}}{\Res(F_i,x-\alpha_j)}
 \qquad (i<j).
\]
Each evaluation at $\alpha_i$ prescribes a unit residue modulo $M_i$,
since evaluation identifies $\Q[x]/(M_i)$ with $K$, even if
$K/\Q$ is not Galois. The nonconstant moduli are pairwise coprime
by induction, and the denominators are nonzero. Use the Chinese remainder theorem
and the interpolation fact to obtain $G_j$. Since $G_j$ takes the
value one at every root of $G_i$, we have $\Res(G_i,G_j)=1$.
Thus $\Res(F_i,G_j)=G_j(\alpha_i)$ for $i<j$, as required.

Set $f_0=\prod_i M_iG_i$. To obtain $f=f_0H$, require
\[
 H\equiv1\pmod{G_i},\qquad
 H(\alpha_i)=\frac{u_i}{\Res(F_i,f_0/F_i)} \quad(1\le i\le r).
\]
Again these prescribe a unit modulo $f_0$. Choose $H$ monic,
squarefree and of sufficiently large degree to give $\deg f\equiv1\bmod m$.
Its roots are unused, and $\Res(F_i,H)=H(\alpha_i)$ gives the diagonal
conditions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
A class in $\Lin$ killed by $b\ge1$ is represented by $\ell(w)/b$ with
$w\in K^\times$, since multiplying a representative by $b$ gives a
principal vector. The class lies in $\Aka$ exactly when $b$ divides
every finite valuation of $w$. For $\T$ we may take $w$ a unit.

Put $b=m\gcd(2,m)$. Write the coefficients in \eqref{eq:coeff} as
\mbox{$c_i=[\ell(w_i)/b]$} and \mbox{$c_{ij}=[\ell(w_{ij})/m]$}.
In Lemma~\ref{lem:crt} choose
\[
  v_{ij}=w_{ij}^{-1},\qquad
  u_i=\begin{cases}w_i^2 & m\text{ odd},\\
                    w_i^{\,1-m} & m\text{ even}.\end{cases}
\]
Equation \eqref{eq:polar} now gives $c_{ij}$ directly.
For odd $m$ we have
\mbox{$(1-m)/m=1/m-1$}. For even $m$ we have
\mbox{$(1-m)^2\equiv1\bmod 2m$}. Thus
\eqref{eq:resultant} gives $q_D(R_{F_i})=c_i$ in both cases.

Send $e_i$ to $R_{F_i}$. In any relation the coefficients on all
roots must be equal modulo $m$. A root of $H$ has coefficient zero,
so every coefficient vanishes, since the root sets of the $F_i$ are
disjoint and nonempty. This proves injectivity even for composite $m$.
By \eqref{eq:coeff} we have equality with $q$ on the whole group in
$\Lin$. Since $q$ takes values in $\Aka$, all the resulting fibres
have integral finite valuations.
\end{proof}

\newpage
\section{Simultaneous realization}\label{sec:sim}
\begin{thm}\label{thm:product}
Let $B$ be any finite abelian group. There is a product $A/\Q$ of
Jacobians with product theta bundle $D$ and an injection
$i:B\hookrightarrow A(K)$ such that every quadratic map $q:B\to\Aka$
has the form
\[
                   q=q_{\varphi^*D}\circ i,\qquad
                   \varphi\in\operatorname{Aut}_{\Q}(A).
\]
Each bundle is symmetric and induces a principal polarization.
For a single map, with $i$ allowed to depend on it, one Jacobian
per distinct nontrivial invariant factor of $B$ suffices.
\end{thm}

\begin{proof}
The trivial group is immediate. Write $B$ in invariant factors
$m_1\mid\cdots\mid m_r$, omitting ones. For each distinct $d=m_i$
let $\rho_d$ retain the coordinates with $d\mid m_j$ and reduce
them modulo $d$, with target $B_d=(\Z/d\Z)^{\#\{j:d\mid m_j\}}$.
The product of the $\rho_d$ is injective. Assign $a_i^2c_i$ and
every $a_ia_jc_{ij}$ with $j>i$ to $d=m_i$. By \eqref{eq:coeff}
their sum for each $d$ defines a quadratic map on $B_d$. This gives
$q=\sum_d q_d\circ\rho_d$ and proves the single-map assertion by
Theorem~\ref{thm:main}.

By Section~\ref{sec:classes} the group of maps is finite.
Choose generators $q_1,\ldots,q_s$, taking one zero map if necessary. For each $d$ apply Theorem~\ref{thm:main} to the map on
$B_d^s$ given by $\sum_j q_{j,d}(x_j)$. The product over $d$ gives a variety
$A_0$ with product theta bundle $D_0$. The $j$th copies of the maps
$\rho_d$ give injections $p_j:B\to A_0(K)$ satisfying
\[
 q_{D_0}\Big(\sum_j p_j(x_j)\Big)=\sum_j q_j(x_j).
\]
In particular the distinct images are mutually orthogonal for the
polar form.

Take $A=A_0^{s+4}$ and $i(x)=(p_1(x),\ldots,p_s(x),0,0,0,0)$.
Write the desired map as $\sum_j n_jq_j$ with all $n_j\ge1$ by
adding periods. By the four-square theorem choose integers $a_{kj}$
with $n_j=1+\sum_{k=1}^4a_{kj}^2$. The group automorphism over $\Q$
\[
      (P,U)\longmapsto (P,U+aP),\qquad
      P\in A_0^s,\quad U\in A_0^4,
\]
has inverse obtained by negating the matrix $a$. On $i(x)$ the
last four factors contribute $\sum_{k,j}a_{kj}^2q_j(x)$ by the
displayed orthogonality. Pulling back the product bundle gives $q$.
\end{proof}

\begin{cor}[One fixed curve]\label{cor:fixed}
Fix $K$, $m\ge2$ and $r\ge1$. Suppose $B$ is a direct summand of
$E=(\Z/m\Z)^r$. There is one curve $C/\Q$ as in
Theorem~\ref{thm:main} with Jacobian $J$ and one theta bundle $D$
such that for every quadratic $q:B\to\Aka$ there is an injection
$i_q:B\hookrightarrow J(K)$ with $q_D\circ i_q=q$.
\end{cor}

\begin{proof}
Choose $j:B\hookrightarrow E$ and $\pi:E\to B$ with $\pi j=1_B$.
Write $\mathcal Q$ for the finite set of these quadratic maps.
Apply Theorem~\ref{thm:main} to the quadratic map
\[
 E^{\mathcal Q}\longrightarrow\Aka,\qquad
 (x_q)_{q\in\mathcal Q}\longmapsto\sum_{q\in\mathcal Q}q(\pi x_q).
\]
The domain is a power of $\Z/m\Z$. To obtain $i_q$, send $b\in B$
to $j(b)$ in the coordinate indexed by $q$ and to zero elsewhere,
then apply the resulting injection. The value is $q(\pi j(b))=q(b)$.
\end{proof}

For example, $\Z/2\Z\oplus\Z/6\Z$ splits off $(\Z/6\Z)^2$ via
$(x,y)\mapsto(3x,y)$ and reduction of the first coordinate modulo two.
The embedding in Corollary~\ref{cor:fixed} may vary. A subgroup alone
need not allow extension of every map. On $\Z/4\Z$, \eqref{eq:coeff}
gives $2q(2)=8q(1)=0$, whereas a quadratic map on the subgroup
$\langle2\rangle$ can take $2$ to a class of order four if $K$ has
positive unit rank.

\newpage
\paragraph{Units and ideals.}
For maps into $\T$, equality of classes gives a $K$-vector in each
fibre with all finite norms one. If the unit rank is positive, a
primitive vector of the log-unit lattice divided by $m\gcd(2,m)$
gives a class of exactly that order. Use it as the coefficient
on $\Z/m\Z$ to attain the bound in \eqref{eq:coeff}.

Every quadratic map to $\Cl(K)$ also occurs after projection.
For a coefficient killed by $b$ in \eqref{eq:coeff}, take a lift $c$
through \eqref{eq:sequence}. Since $bc\in\T$ and multiplication by
$b$ on $\T$ is surjective, there is a $t\in\T$ with $bt=bc$.
Then $c-t$ is a lift killed by $b$.

\paragraph{A nonzero mixed term in genus two.}
Over $K=\Q(\sqrt{-5})$ take the curve
\[
 y^2=x(x-2)\big(x^3-2x^2+(x-1)/2\big).
\]
Write $f$ for the polynomial on the right. The cubic has discriminant
$-53/4$ and \mbox{$f'(0)=f'(2)=1$}. Thus $q_D(R_0)=q_D(R_2)=0$, but
\eqref{eq:polar} gives $q_D(R_0+R_2)=[-\ell(2)/2]$.
Indeed, for $F=x(x-2)$ the resultant in \eqref{eq:resultant} is
$-1/4$, giving $\ell(2)/2$, which differs by the principal vector
$\ell(2)$. The representative $-\ell(2)/2$ gives the ideal
$\mathfrak p=(2,1+\sqrt{-5})$ since $\mathfrak p^2=(2)$. This ideal is nonprincipal as
$a^2+5b^2=2$ has no integral solution. Checking only the generators
would miss the obstruction to choosing a vector of finite norms one.

%% file: kummer.tex
\section{Prescribing Kummer classes}\label{sec:kummer}
The same off-diagonal calculation has an application before taking
absolute values. Evaluating $x-a$ is classical in descent on cyclic
covers, as in Poonen and Schaefer \cite[\S\S5, 9]{PS}. Here we choose
the cover for a prescribed subgroup over a fixed field.

\begin{cor}\label{cor:kummer}
Let $m\ge2$ and let $V\subseteq K^\times/K^{\times m}$ be a subgroup
generated by $r$ classes. There is an isogeny $X\to J$ over $\Q$
with kernel $\mu_m$ and $J$ a Jacobian over $\Q$ such that
\[
  \dim J\le\frac{(m-1)(m+r[K:\Q])}{2},\qquad
  \delta\big(J(K)[m]\big)\supseteq V ,
\]
where $\delta:J(K)\to H^1(K,\mu_m)=K^\times/K^{\times m}$ is
the connecting map.
\end{cor}

\begin{proof}
Multiply $x$, $x-1$ and the minimal polynomials over $\Q$
of representatives $v$ of the generators, counting each distinct monic
factor once. Add at most $m-1$ new distinct monic linear factors to
make the degree $d$ of the product $f$ congruent to $1$ modulo $m$.
Then \mbox{$m+1\le d\le m+1+r[K:\Q]$}, giving the bound by
Riemann--Hurwitz.

On the Jacobian of $y^m=f(x)$ take $N=\BB(-,R_0)$, of exact
order $m$ in the geometric Picard group by the ramification relation
and the principal polarization. The nonzero vectors $N^\times$
form an extension of $J$ by $\Gm$ via the first law of $\BB$.
The map $N^\times\to\Gm$ taking the $m$th power under the
trivialization from $mR_0=0$ is a homomorphism by interchange.
Its kernel $X$ is finite étale over $J$ with fibre $\mu_m$ at zero.
It is geometrically connected. Indeed the direct image of its
structure sheaf is $\bigoplus_{j=0}^{m-1}N^{-j}$, and a nontrivial
torsion line bundle has no nonzero global section even geometrically,
since a power of such a section would be a nonzero constant.
Thus $X$ is a smooth, projective, geometrically connected
group variety, and $X\to J$ is an isogeny.

Each representative $v$ is nonzero. In the basis $s_0(A_v)$ of
$N(R_v)$, \eqref{eq:sb} gives the fibre equation $z^m=v$ with
$\mu_m$ acting by multiplication. By Kummer theory \cite{Kummer}
we obtain $\delta(R_v)=[v]$. Since $R_v\in J(K)[m]$, the image
contains all of $V$.
\end{proof}

In particular one can include the image of
$H^1_{\mathrm{fppf}}(\OO_K,\mu_m)$, finite by the Kummer sequence,
the unit theorem and finiteness of the class group.

%% file: references.tex
\section*{Relation to integral specialization}
Gillibert and Levin \cite[Theorem 2.4 and Remark 2.9]{GL}
specialize torsion line bundles via Kummer torsors to obtain ideal
classes over varying fields. Gillibert \cite[Theorems 1.1--1.2]{Gill}
proves surjectivity results on integral models, including a torsion
construction under capitulation and elliptic rank hypotheses.
Gillibert and Wuthrich \cite[Theorem 5.1]{GW} identify a class map
from elliptic descent with a logarithmic class group pairing.
Here the field is fixed in advance. Corollary~\ref{cor:kummer} concerns
the generic fibre only. We make no assertion about isogenies of Néron models.

\section*{Verification}
The accompanying Lean file checks the coefficient periods, the order
bound, the expansion on natural representatives and two integer
identities. The Python tests check examples. The geometric arguments,
interpolation, simultaneous constructions and isogeny proof have no
formal verification.